\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\newcommand{\ClassLine}{%
\noindent{\small\textit{Mathematics Subject Classification (2020).}
 Primary 68Q25. Secondary 05B35, 14M15.}}
\newcommand{\Credits}{%
\section*{Classification and contributions}
\noindent\textit{arXiv classes.} Primary math.CO (Combinatorics).
Secondary cs.CC (Computational Complexity).

\smallskip
\noindent\textit{Keywords.} Linear computations, read cost, flags,
invariant subspaces, represented matroids.

\smallskip
\noindent\textit{Contributor.} Mingli Yuan
(\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}).

\smallskip
\noindent\textit{Contributions and AI use.}
Mingli Yuan proposed asking when different continuations of a
calculation can share an optimal history and how to measure the cost
of incompatible choices. In dialogue with Yuan, OpenAI's ChatGPT and
Codex developed the model, proofs, examples, diagrams and computational
checks. The text was primarily AI-generated. The proofs do not depend
on the computational checks.}

\hypersetup{
 pdftitle={The cost of a shared prefix in ordered linear computations},
 pdfauthor={Mingli Yuan},
 pdfsubject={math.CO, cs.CC. MSC2020 68Q25, 05B35, 14M15},
 pdfkeywords={linear computations, read cost, flags, invariant subspaces, represented matroids}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}

\newcommand{\opt}{\operatorname{OPT}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\newcommand{\prc}{\mathcal E}
\newcommand{\zeros}{\mathcal Z}
\newcommand{\mdeg}{m_d}
\newcommand{\leg}[2]{D^{#1}_{#2}}
\newcommand{\Span}{\operatorname{span}}
\title{\vspace{-1.5em}The cost of a shared prefix\\in ordered linear computations}
\author{Mingli Yuan}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
A computation must choose which linear measurements to keep before
learning which of two continuations will follow. For three blocks of
width $d$ on each side of the decision, with a prescribed storage
profile, the cost of delaying the decision is at most one read over
any field. Even the ranks of all labelled subsets of the requested
forms need not determine this cost. For transverse flags we compute
the additional cost of nesting the retained spaces across storage
levels. Summed over the internal levels, its sharp maximum is $d-\lceil\log_2(d+1)\rceil$.
For infinitely many $d$ this entire gap occurs between two tasks
having the same subset ranks and exactly one common optimal space at
each level. We also realize the one-read gap with five slots and
twenty-one prescribed products per path.
\end{abstract}
\ClassLine

\section{When every storage level has a unique optimum}
A stored list of measurements determines a subspace, which we call
its \emph{history}. Suppose two possible futures must share that
history. If each storage budget admits exactly one history optimal
for both futures, can a larger budget always retain the smaller
budget's solution?

Over $\F_{11}$ the answer depends on a single coefficient. The two
tasks below have the same ranks on every subset of their labelled
forms. For each path the optimal costs agree under every assignment
of capacities. The two relevant budgets retain three and six scalars.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{lccc}
\hline
 & \multicolumn{2}{c}{Common optimal histories} & Extra reads for\\
Parameter & Three slots & Six slots & nesting the two\\ \hline
$a=1$ & 1 & 1 & 0\\
$a=2$ & 1 & 1 & 1\\ \hline
\end{tabular}
\end{center}
The missing information is whether the smaller space lies in the larger.
Section~\ref{sec:examples} gives both spaces explicitly. We first show
how an ordered prefix and two continuations give three flags in one
vector space.
\smallhead{Two sources of loss.}
In one direction, fixing a history before hearing the branch label
can cost a read at a given level. In the other, a history that is
perfect at that level may rule out a perfect history later. The
second effect can accumulate even when the first vanishes at every
level. Theorems~\ref{th:cost} and~\ref{th:sharp} separate the two
costs and give a sharp bound for the second under a transversality
hypothesis.
\clearpage
\section{One decision and two ways to charge for it}\label{sec:model}
Let $V$ have dimension $3d$ over a field $K$, with $d\ge2$. Each read returns $\xi(v)$ for an unknown $\xi\in V^*$ and a member $v$ of
the union of all specified bases, including those on an unchosen
branch. Each read costs one. At a site with demand $D$
and capacity $s$, a list of at most $s$ stored scalars must linearly determine
$\xi|_D$. The span of their forms is the state. Linear combinations
and deletion are free. One may discard before loading. Our upper
bounds fit all incoming and newly read values in the arriving capacity.

The schedule starts empty, is deterministic and cannot depend on
input values. No output or auxiliary storage carries input information. The two
continuations are known as possibilities. Their label is revealed
for free after a common state has been chosen, and gives no value of
$\xi$. The objective is the larger of the two total read counts.

For $F=A,B,C$ fix an ordered decomposition into three based $d$-spaces
and its flag
\[
 V=\leg F1\oplus\leg F2\oplus\leg F3,\qquad
 F_i=\bigoplus_{j\le i}\leg Fj,\qquad F_0=0.
\]
At level $1\le k<d$ each $\leg Fi$ has capacity $s_i=d+(3-i)k$.
Serve $A$ in reverse order, retain a space $H$ of dimension at most
$h=3k$, and serve the revealed flag in forward order.
\begin{center}
\begingroup%
\definecolor{Ink}{HTML}{1A3345}%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{91431D}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\small,text=Ink,inner sep=1pt},
 arrow/.style={-{Stealth[length=1.5mm]},line width=.55pt,Ink!75}]
\foreach \x/\i/\lab in {7/3/d,25/2/d+k,43/1/d+2k}{
 \fill[Ink!6] (\x-8,10) rectangle (\x+8,23);
 \node at (\x,19) {$D^A_{\i}$};
 \node[font=\footnotesize] at (\x,13.5) {$\lab$};
}
\foreach \x in {15,33}{\draw[Ink!70] (\x,16.5)--++(2,0);}
\draw[arrow] (51,16.5)--(57.5,16.5);
\fill[Sea] (58,9.5) rectangle (76,23.5);
\node[text=white] at (67,19) {$H$};
\node[text=white] at (67,13.5) {$3k$};
\draw[Ink!70] (76,16.5)--(83,16.5);
\foreach \y/\f/\cc in {25/B/Sea,8/C/Clay}{
 \draw[arrow] (83,16.5)--(83,\y)--(90,\y);
 \foreach \x/\i/\lab in {99/1/d+2k,119/2/d+k,139/3/d}{
  \fill[\cc!8] (\x-8.8,\y-6.5) rectangle (\x+8.8,\y+6.5);
  \node[text=\cc] at (\x,\y+2.5) {$D^\f_{\i}$};
  \node[font=\footnotesize] at (\x,\y-3) {$\lab$};
 }
 \foreach \x in {107.8,127.8}{\draw[Ink!70] (\x,\y)--++(2.4,0);}
}
\fill[Ink] (83,16.5) circle (.8);
\node[font=\footnotesize] at (25,5.5) {common prefix};
\node[font=\footnotesize] at (67,5.5) {retain};
\end{tikzpicture}%
\endgroup%

\end{center}
\noindent
Figure 1. The lower row of each block gives its total capacity.
The cut at $H$ carries no additional demand.

\smallhead{Two costs.}
Let $\opt_k$ be the minimum worst cost. Write $c_k=6d-3k$ and
$\Delta_k=\opt_k-c_k$. We prove that knowing either path in advance
costs exactly $c_k$. For a schedule $\pi_k$ let $R_k(\pi_k)$ be its
worst cost minus $c_k$. Define
\begin{equation}\label{eq:charges}
 I=\sum_{k=1}^{d-1}\Delta_k,\qquad
 N=\min_{H_1\subseteq\cdots\subseteq H_{d-1}}
       \sum_{k=1}^{d-1} R_k(\pi_k),\qquad \prc=N-I .
\end{equation}
The minimum runs over tuples of schedules with the indicated cut
spaces. The bases are fixed. Levels are separate executions. Only the subspaces at the
cuts must nest. Thus $\prc$ charges solely for nesting.

\begin{theorem}\label{th:one}
For all triples over all fields, $\Delta_k\in\{0,1\}$. One can
use nested histories at all levels, keeping either specified path
optimal and paying at most one extra read on the other.
\end{theorem}
\noindent
Sections~\ref{sec:cuts}--\ref{sec:deform} prove this theorem.
Section~\ref{sec:nest} computes $N$ and $\prc$ and gives a sharp bound for transverse triples.
\clearpage
\section{What the prefix can leave behind}\label{sec:cuts}
For $Y\le V$ of dimension $r\le h$, put
\[
 e_F(Y)=\max_{1\le i\le3}\{r-\dim(Y\cap F_i)-(3-i)k\}.
\]
The last term is zero. In particular $0\le e_F(Y)\le r$. If $r=h$, the first two terms are the deficits
in the requirements $\dim(Y\cap F_i)\ge ik$.

\begin{proposition}\label{prop:charge}
For a common history $Y$, the prefix costs at least $3d+e_A(Y)$.
Equality holds when $e_A(Y)=0$. The minimum subsequent cost on
path $F\in\{B,C\}$ is $3d-r+e_F(Y)$. Moreover,
\begin{equation}\label{eq:min}
 \Delta_k=\min_{\substack{\dim H=3k\\e_A(H)=0}}
                 \max\{e_B(H),e_C(H)\}.
\end{equation}
\end{proposition}
\begin{proof}
Split a leg at the instant of service of block $i$. Include that
block on both sides. The first part must span its demands using
its starting state and reads. The second uses the state at the
split and its remaining reads. The rank of a span bounds from below
the number of scalar values needed to recover all its forms. On the prefix count $Y$ as a final
demand. On a continuation count it as given. The two bounds are
\[
 (4-i)d+\dim(A_i+Y)-s_i,\qquad
 \dim(F_i+Y)-r+(4-i)d-s_i.
\]
Taking maxima proves both lower bounds, even with arbitrary read
directions. If $e_A(Y)=0$, read each prefix block in full. Before
block $i$ retain the projection of $Y$ onto the already served blocks
along $A_i$. This takes $r-\dim(Y\cap A_i)\le s_i-d$ slots.
The new block permits the next projection.

For a continuation take a basis of $Y$ adapted to $Y\cap F_i$ in
increasing order. The first $r-e_F(Y)$ vectors span a space $W$
with $e_F(W)=0$. Indeed
$\dim(W\cap F_i)=\min\{\dim W,\dim(Y\cap F_i)\}$.
Enter block $i$ with the projection of $W$ along
$F_{i-1}$ onto the unserved blocks. Its intersection with $\leg Fi$
has dimension $\dim(W\cap F_i)-\dim(W\cap F_{i-1})$. Extend this
intersection from the given block basis. The total space used is
$d+\dim W-\dim(W\cap F_i)\le s_i$. Subtract the served block to
obtain the next projection. The savings telescope to $\dim W$.

Finally, apply the same truncation to $Y$ along $A$ to obtain $W$
of dimension $w=r-e_A(Y)$. In $V/W$ take the first $h-w$ members
of a basis adapted to $(A_i+W)/W$. Their span lifts to an $h$-space
$H$ containing $W$. Then
\[
 \dim(H\cap A_i)=\min\{id,\dim(W\cap A_i)+h-w\}\ge ik .
\]
For either future, $e_F(H)\le h-r+e_A(Y)+e_F(Y)$ since
$\dim(H\cap F_i)\ge\dim(Y\cap F_i)-e_A(Y)$. Thus the new prefix
and either continuation together cost no more than the corresponding
old lower bound, since
\[
  3d+(3d-h+e_F(H))\le
  (3d+e_A(Y))+(3d-r+e_F(Y)).
\]
This proves~\eqref{eq:min}.
\end{proof}
\noindent The last step matters for a shared prefix. It replaces an
arbitrary state by the same full-size state for both continuations
and never increases either path cost. It does not require the
requested cut space $Y$ to be one of the input blocks.
\clearpage
\section{The operator defined by three flags}\label{sec:operator}
Write $\zeros_k$ for the $3k$-spaces satisfying
$\dim(H\cap F_i)\ge ik$ for $F=A,B,C$ and $i=1,2$. By the read
bounds these are precisely the histories permitting cost $c_k$ on
both paths. A smaller space cannot give this cost.

Call the triple \emph{transverse} if
\begin{equation}\label{eq:tr}
 V=A_1\oplus B_1\oplus C_1,\qquad
 F_1\cap G_2=0\quad(F\ne G).
\end{equation}
The space $A_2\cap(B_1\oplus C_1)$ is the graph of an isomorphism
$\alpha:B_1\to C_1$, by its dimension and injectivity of both projections.
Cyclically obtain $\beta:C_1\to A_1$ and $\gamma:A_1\to B_1$. Use
$\beta\alpha$ and $\beta$ to identify $B_1,C_1$ with $U=A_1$. The
return map $T=\beta\alpha\gamma$ on $U$ is intrinsic up to basis change.
In $U^3$ the first spaces are the three coordinate summands and
\begin{equation}\label{eq:graphs}
 A_2=\{(x,y,y)\},\quad B_2=\{(x,y,x)\},\quad C_2=\{(x,Tx,z)\}.
\end{equation}
Every invertible $T$ occurs. These graphs are the finite-dimensional
version of the configuration in \cite[Section~7]{BCDLT}.

\begin{proposition}\label{prop:operator}
For a transverse triple, $X\mapsto X^{\oplus3}$ is an inclusion-preserving
bijection from the $T$-invariant $k$-spaces onto $\zeros_k$, with
inclusion-preserving inverse. In particular $\Delta_k=0$ exactly
when the characteristic polynomial $\chi_T$ has a degree-$k$ divisor over $K$.
\end{proposition}
\begin{proof}
The three first-space inequalities exhaust the available $3k$
dimensions. Thus $H=X\oplus Y\oplus Z$ with all three dimensions
$k$. The second-space intersections have dimensions
\[
 k+\dim(Y\cap Z),\quad k+\dim(X\cap Z),\quad
 k+\dim(X\cap T^{-1}Y).
\]
They force $X=Y=Z=TX$, which also suffices. Projection onto the first
summand recovers $X$ and preserves containment. Restriction to an
invariant space gives a factor of $\chi_T$. Conversely, in the
$p$-primary part of the $K[u]$-module defined by $T$, each simple
quotient in a composition series is $K[u]/(p)$. Taking initial
segments in each part realizes every divisor degree.
\end{proof}

\smallhead{A chain with at most one missed dimension.}
Take successive iterates of a nonzero vector up to the first
dependence. Their span is invariant. Repeat in the quotient and lift
the resulting basis. Its initial spaces $X_k$ satisfy
$\dim(X_k+TX_k)\le k+1$, since only the last vector can map outside. At the end of each group
the entire initial space is invariant.
For $H_k=X_k^{\oplus3}$ all requirements hold except possibly at
$C_2$, where the dimension is
\[
 k+\dim(X_k\cap T^{-1}X_k)=3k-\dim(X_k+TX_k)\ge2k-1.
\] Interchanging $B,C$
gives the other choice of optimal path.
\smallhead{Why the prefix matters.}
Take any $k$-space $X$. For $A,B$ alone use the three components
$(X,X,X)$. For $A,C$ alone use $(X,TX,TX)$. Without the prefix,
$(X,TX,X)$ works for $B,C$ together. The restriction on $X$ appears
only when all three flags constrain the same cut.
\clearpage
\section{Specialization and prescribed optimal levels}\label{sec:deform}
We need the whole chain over the original field, even when that
field is finite or the flags do not satisfy~\eqref{eq:tr}.

\begin{proof}[Proof of Theorem~\ref{th:one}]
Choose adapted basis matrices $M_F$ for the given flags and $N_F$
for a transverse triple, for instance~\eqref{eq:graphs} with $T=\operatorname{id}$.
Over $K(t)$ use the columns of
\[
 M_F(t)=(1-t)M_F+tN_F.
\]
All determinants required for invertibility and~\eqref{eq:tr} are
nonzero at $1$. Apply the construction of Section~\ref{sec:operator}
over $K(t)$ with $B$ the preferred path.

For each subspace $S$ used in the construction let
$S_R=S\cap R^{3d}$, where $R=K[t]_{(t)}$. Clearing denominators
gives $\rank S_R=\dim S$. The quotient $R^{3d}/S_R$ is torsion-free,
hence free over this discrete valuation ring. Thus $S_R$ is a direct
summand and its reduction $\bar S\le K^{3d}$ has dimension $\dim S$.
Inclusions survive. Applying the same argument to intersections gives
\[
 \overline{S\cap S'}\ \subseteq\ \bar S\cap\bar S',
 \qquad \dim(\bar S\cap\bar S')\ge\dim(S\cap S').
\]
The flag matrices are invertible over $R$ since their determinants
are units at $0$. They reduce to the given flags. The reduced
histories form a chain and satisfy all required inequalities,
including $\dim(H_k\cap C_2)\ge2k-1$. Proposition~\ref{prop:charge}
implements the chain. Swap $B,C$ to favor the other path. This also
proves that the individual path optimum is $c_k$.
\end{proof}

\begin{lemma}[Filling a gap]\label{lem:insert}
Put $\zeros_0=\{0\}$ and $\zeros_d=\{V\}$. Any nested selection
from some of the $\zeros_k$ extends to a chain as in
Theorem~\ref{th:one} with either path preferred.
\end{lemma}
\begin{proof}
Include both endpoints. Between successive selected $H_a,H_b$ with $b-a>1$ set
$D=b-a$. For each flag in turn define in the $3D$-dimensional space $H_b/H_a$
\[
 E_i=((H_b\cap F_i)+H_a)/H_a,\qquad
 \sigma_i=\dim(H_a\cap F_i)-ia .
\]
Then $\dim E_i\ge iD-\sigma_i$. In a complete flag refining the
$E_i$ take $G_i$ of dimension $iD$. Since $G_i,E_i$ are comparable,
$\dim G_i-\dim(G_i\cap E_i)\le\sigma_i$.
Apply the geometric construction above to the three new flags.
If the space at level $j$ meets $G_i$ in dimension at least
$ij-\epsilon$, it meets $E_i$ in at least $ij-\epsilon-\sigma_i$.
For a quotient space $L$ with preimage $\widetilde L$ in $H_b$,
\[
 \dim(\widetilde L\cap F_i)=\dim(H_a\cap F_i)+\dim(L\cap E_i),
\]
since the restriction of the quotient map is onto $L\cap E_i$.
Lifting therefore adds exactly $\dim(H_a\cap F_i)=ia+\sigma_i$ to the latter
intersection dimension. This gives the desired bound at $a+j$.
\end{proof}
\smallhead{Why the profile is specified.}
A binary fork alone gives no constant bound. Read $U\oplus W$ in
one site for complementary $d$-spaces, keep $d$ values, then request
$U$ or $W$. Each disclosed path costs $2d$. The dimensions retained
in the two summands sum to at most $d$. Hence the worst loss is at
least $\lceil d/2\rceil$, attained by splitting the slots as evenly
as possible.
\clearpage
\section{The price of retaining previous choices}\label{sec:nest}
Let $S=\{k:\zeros_k\ne\varnothing\}$, endpoints included. Let $m$
be the largest number of strict inclusions in a chain drawn from
these sets. Thus a longest chain has $m+1$ members including $0,V$.

\begin{theorem}\label{th:cost}
For all triples,
\[
 I=d+1-|S|,\qquad N=d-m,\qquad \prc=|S|-1-m .
\]
For a transverse triple, list the degrees of the irreducible factors
of $\chi_T$ with multiplicity as $b_1,\ldots,b_\ell$. Then $m=\ell$
and $S$ is the set of subset sums of this list. In particular,
\begin{equation}\label{eq:upper}
 \boxed{\quad \prc\le d-\mdeg,\qquad \mdeg=\lceil\log_2(d+1)\rceil .\quad}
\end{equation}
The bound for transverse triples is attained for every $d$.
\end{theorem}
\begin{proof}
Theorem~\ref{th:one} gives the formula for $I$. Any nested plan
has at most $m-1$ internal levels with zero loss, because equality
requires the history to be in $\zeros_k$. The rest cost at least
one each. Extend a longest chain by Lemma~\ref{lem:insert}. This
attains $N=d-m$ and proves the third identity by subtraction.

Under~\eqref{eq:tr}, Proposition~\ref{prop:operator} gives $S$ and
identifies chains with chains of submodules. The composition length
is $\ell$, including repeated factors. Thus
\[
 \prc\le\min\{d,2^\ell-1\}-\ell .
\]
If $\ell\ge\mdeg$ the claim follows. Otherwise
$2^\ell-1-\ell\le 2^{\mdeg-1}-\mdeg\le d-\mdeg$.

For equality take $\mdeg-1$ powers $1,2,\ldots,2^{\mdeg-2}$ and one
last degree $r=d-(2^{\mdeg-1}-1)$. The first subset sums fill
$[0,2^{\mdeg-1}-1]$. Since $1\le r\le 2^{\mdeg-1}$, adding the
translate by $r$ fills $[0,d]$. This is the interval argument behind
Brown's criterion \cite{Brown}. Such a degree list is realized, for
instance, by a companion matrix for the product of the polynomials
$u^{b_j}-2$ over $\mathbb Q$, by Eisenstein's criterion.
\end{proof}

\smallhead{What the subtraction removes.}
For one irreducible polynomial of degree $d$ every internal level
already loses one read. Thus $N=d-1$ but $\prc=0$. For degrees
$(1,2)$ both internal levels are individually optimal and $N=\prc=1$.
The bound in~\eqref{eq:upper} uses transversality. The three formulas
in the first line of the theorem do not.
\smallhead{The field factors in the earlier covering problem.}
Let $T$ be multiplication by a nonzero primitive element of a finite
separable extension $E/K$. After extending to $L$, write
$E\otimes_K L=\prod E_j$ and $d_j=[E_j:L]$. Invariance under $T$
is invariance under this entire algebra, so the subspaces in
Proposition~\ref{prop:operator} correspond to ideals. Consequently
\[
 \sum_{k=0}^d |\zeros_k|z^k=\prod_j(1+z^{d_j}).
\]
Here counts determine the degree multiset. The least positive exponent
gives the least degree and its coefficient gives the multiplicity.
Divide out these factors and repeat in $\mathbb Z[z]$.

By \cite[Theorem~1.1]{Covers}, a nested family of minimum covers
exists exactly when all $d_j$ are equal. Here all levels are individually
lossless exactly when the subset sums fill $[0,d]$. A full
lossless chain exists exactly when every $d_j=1$.
\clearpage
\section{Ranks, labels and the choice of reads}\label{sec:rank}
Keep every scalar occurrence labelled, including its site and branch.
The data considered here are the ranks of the spans of all subsets
of this one list. Subsets may use both branches.

\begin{lemma}[Restricting reads]\label{lem:local}
A schedule that can read any linear form can be replaced, on the
same tree, by one that reads only members of the current demand
basis. No root-to-site read count increases.
\end{lemma}
\begin{proof}
At the previous site write $M$ for the old schedule's state and
$L\subseteq M$ for the replacement's. At the next site the old
schedule spends $b$ reads to reach $M'\supseteq D$. Retain
$L\cap M'$ and extend it to $L'=(L\cap M')+D$ using $r$ members
of the current basis. The arriving capacity suffices since
$L'\subseteq M'$. We have
\[
 r+\dim M'-\dim L'
 =\dim M'-\dim(M'\cap L)\le b+\dim M-\dim L.
\]
Indeed $M'$ lies in the sum of $M$ and the span of the $b$ reads.
Sum from the empty state and drop the final nonnegative difference
of dimensions. Each replacement uses only the prescribed
old transition at that node. An empty cut is a site with $D=0$.
\end{proof}
\noindent
The replacement can change the cut space. We use the lemma only
for individual paths, where no nesting constraint is imposed.

\medskip\noindent
Take~\eqref{eq:graphs}, with bases $x_i,y_i,z_i$ in the three summands.
Choose $T e_i=e_{i+1}$ for $i<d$, $T e_d=\sum_j a_j e_j$ with
$a_1\ne0$. Thus $\chi_T(u)=u^d-\sum_j a_j u^{j-1}$. Use these bases
of the three blocks, listing columns in increasing index order.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{clll}
\hline
 & First & Second & Third\\ \hline
$A$ & $x_i$ & $y_i+z_i$ & $z_i$\\
$B$ & $y_i$ & $x_i+z_i$ & $z_i$\\
$C$ & $z_i$ & $x_i+y_{i+1}\ (i<d),\quad v=x_d+\sum_j a_j y_j$ & $x_i$\\
\hline
\end{tabular}
\end{center}
After merging repeated columns, all but $v$ are coordinate vectors
and edge sums on the path
\begin{equation}\label{eq:path}
 y_1,z_1,x_1,y_2,z_2,x_2,\ldots,y_d,z_d,x_d .
\end{equation}
\begin{center}
\begingroup%
\definecolor{Ink}{HTML}{1A3345}%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{95401E}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\small,text=Ink,inner sep=0pt}]
\foreach \i in {0,1,2}{
 \fill[Sea!5] ({13+45*\i},0) rectangle ++(43,19);
}
\node[text=Sea,anchor=west,font=\footnotesize] at (0,15) {$v$};
\node[anchor=west,text=Clay,font=\footnotesize] at (0,4) {sign};
\draw[Ink!65,line width=.6pt] (19,9.5)--(139,9.5);
\foreach \i/\name/\val/\sgn in
{0/y_1/a_1/+,1/z_1/0/-,2/x_1/0/+,3/y_2/a_2/-,4/z_2/0/+,5/x_2/0/-,6/y_3/a_3/+,7/z_3/0/-,8/x_3/1/+}{
 \begin{scope}[xshift={(\i*15+19)*1mm}]
   \node[fill=Ink!4,inner xsep=1.1mm] at (0,9.5) {$\name$};
   \node[font=\footnotesize,text=Clay] at (0,3.6) {$\sgn$};
   \node[font=\footnotesize,text=Sea] at (0,15.5) {$\val$};
 \end{scope}
}
\end{tikzpicture}%
\endgroup%

\end{center}
\noindent
Figure 2. For $d=3$, the top row gives the coefficients of $v$.
In any remaining interval, multiply them by the signs below the path.

\medskip\noindent
A selected set of edges leaves interval components, including
singletons. Modulo their sums, each component contributes one
coordinate with alternating signs. Selecting any coordinate vector
in it kills this coordinate. Thus the rank increase on adjoining $v$
depends only on which consecutive sums of
\begin{equation}\label{eq:list}
 a_1,\ -a_2,\ \ldots,\ (-1)^{d-1}a_d,\ (-1)^{d-1}
\end{equation}
vanish. Indeed these sums are its coordinates on the surviving
components, with empty sums allowed. This direct elimination is
related to gain-graph representations \cite{Zas}.
\clearpage
\section{Two separations over small fields}\label{sec:examples}
Equal vanishing patterns in~\eqref{eq:list} imply equal subset ranks,
also after restoring repeated labels. They also imply equal individual
path costs for \emph{every} capacity profile. The $A,B$ path is
unchanged. On $A,C$, multiply $y_j,z_j$ and, for $j>1$, $x_{j-1}$
by the same scalar $a'_j/a_j$, taking $1$ at a common zero.
Leave $x_d$ fixed. This sends every requested direction to its
counterpart up to scale. Lemma~\ref{lem:local} removes any use of
off-path forms in either task.

\smallhead{A one-read gap at a single level.}
Over $\F_5$ take $d=2$, $k=1$ and $(a_1,a_2)=(a,0)$.
The lists $(4,0,-1)$ and $(2,0,-1)$ have the same zero sums.
The polynomials $u^2-4$ and $u^2-2$ have two and zero roots in
$\F_5$, respectively. Thus the two worst costs are $9$ and $10$.
In either task there are $6^3=216$ optimal cut spaces for each
path separately. Indeed $A_1,A_2\cap B_2,B_1$ form a direct
decomposition. A history optimal for $A,B$ must meet each in at
least a line, by intersecting the two second-level requirements.
Any three such lines suffice. The same argument applies to $A,C$.

\begin{center}
\begingroup%
\definecolor{Ink}{HTML}{1A3345}%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{95401E}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\small,text=Ink,inner sep=1pt}]
\fill[Ink!4] (0,0) rectangle (72,32);
\fill[Ink!4] (74,0) rectangle (148,32);
\node[font=\small\bfseries,text=Sea] at (36,27.5) {One level over $\mathbb F_5$};
\node[font=\small\bfseries,text=Sea] at (111,27.5) {Two levels over $\mathbb F_{11}$};
\foreach \x/\lab/\d/\col in {0/4/2/Sea,36/2/0/Clay}{
 \begin{scope}[xshift=\x mm]
  \node at (18,21.5) {$a=\lab$};
  \node at (7,15) {$216$};
  \node at (29,15) {$216$};
  \draw[\col,line width=.55pt] (7,12.7) -- (18,7.8) -- (29,12.7);
  \fill[\col] (18,5.3) circle (3);
  \node[text=white,font=\small\bfseries] at (18,5.3) {\d};
 \end{scope}}
\foreach \x/\lab/\col in {76/1/Sea,111/2/Clay}{
 \begin{scope}[xshift=\x mm]
 \node at (18,21.5) {$a=\lab$};
 \ifnum\lab=1 \draw[\col,line width=.85pt] (18,6)--(18,15);\fi
 \draw[fill=\col,draw=\col] (18,5.5) circle(1.2);
 \draw[fill=white,draw=\col,line width=.85pt] (18,15) circle(1.5);
 \node[font=\footnotesize,anchor=east] at (15,15) {$H_2$};
 \node[font=\footnotesize,anchor=east] at (15,5.5) {$H_1$};
 \ifnum\lab=1 \node[anchor=west,font=\footnotesize,text=\col] at (20,10.3) {nested};
 \else \node[anchor=west,font=\footnotesize,text=\col] at (20,10.3) {$H_1\nsubseteq H_2$};\fi
 \end{scope}}
\end{tikzpicture}%
\endgroup%

\end{center}
\noindent
Figure 3. At left the lower circles count common histories among
216 choices on either path. At right the two optimal spaces are
nested in one task and complementary in the other.

\smallhead{A gap caused entirely by nesting.}
Over $\F_{11}$ take $d=3$ and $(a_1,a_2,a_3)=(a,-3,3)$. Neither
$(1,3,3,1)$ nor $(2,3,3,1)$ has a vanishing nonempty interval sum.
The two polynomials are
\[
 (u-1)^3,\qquad (u-1)^3-1=(u-2)(u^2-u+1).
\]
The quadratic is irreducible since $-3$ is nonsquare in $\F_{11}$. A companion operator is cyclic, so
invariant spaces correspond to ideals of $K[u]/(\chi_T)$, one per
monic divisor. For a divisor $h$ of degree $k$ the ideal
generated by $\chi_T/h$ has dimension $k$. Both tasks have a unique invariant line and plane.
In coordinates $(x,y,z)$ on $U$, they are
\[
\begin{array}{c|cc}
a&\text{line generator}&\text{plane equation}\\ \hline
1&(1,-2,1)&x+y+z=0\\
2&(1,-1,1)&3x+6y+z=0
\end{array}
\]
Indeed $T(x,y,z)=(az,x-3z,y+3z)$. For $a=1$ the line
lies in the plane. For $a=2$ the plane form takes value $-2$ on
the generator. Passing to three copies yields the actual histories
of dimensions three and six. Thus $I=0$ for both tasks while
$N$ is respectively zero and one.

Unlike the product of fields in Section~\ref{sec:nest}, the algebra for
$a=1$ has a nonzero nilpotent. Both counting polynomials are
$1+z+z^2+z^3$, but only for $a=2$ does the factorization
$(1+z)(1+z^2)$ describe the simple field summands.
\clearpage
\section{Sharp separation over a common finite field}\label{sec:sharp}
The rank comparison extends simultaneously to every level. Here
the block bases stay fixed as $k$ varies.

\begin{theorem}\label{th:sharp}
For every $d\ge2$ there are two transverse tasks over the same
finite field with identical labelled subset ranks and identical
individual path costs for every capacity profile. Both have
$\Delta_k=0$ at every level. One has $\prc=0$ and the other has
$\prc=d-\mdeg$. When $d=2^m-1$, $m\ge2$, each can be chosen with
exactly one common optimal history at each level.
\end{theorem}
\begin{proof}
In fact fix any list $b_1,\ldots,b_\ell$ of positive degrees summing
to $d$. Choose a prime $p>2^d$ and $q$ a sufficiently large power
of $p$ with every $b_j\mid q-1$. This is possible by the finite order
of $p$ modulo the least common multiple of the degrees
(with no restriction when all are one). For a
generator $g$ of $\F_q^\times$ consider the companion matrices of
\[
 f_t(u)=\prod_{j=1}^{\ell}\big((u-1)^{b_j}-g t^{b_j}\big),
 \qquad t\in\F_q .
\]
For $t=0$, the list in~\eqref{eq:list} consists of the binomial
coefficients of order $d$ up to a common sign. No nonempty
consecutive sum vanishes, by the choice of $p$. Each sum is a
polynomial in $t$ of degree at most $d$ with nonzero constant term.
Choose $q-1>d\binom{d+2}{2}$ and then a nonzero $t$ avoiding all
their roots. In particular $a_1\ne0$. The two tasks have the asserted
rank and path agreements by Sections~\ref{sec:rank}--\ref{sec:examples}.

For this $t$, each displayed factor is irreducible. For $b=b_j$
and $\alpha^b=g$ the quotient $\alpha^q/\alpha=g^{(q-1)/b}$ has
order $b$ in $\F_q^\times$. Thus the Frobenius orbit of $\alpha$
has length $b$, as does that of $1+t\alpha$. This works also when
a degree occurs more than once.

Take the degree list attaining equality in Theorem~\ref{th:cost}.
Its subset sums cover every level. The comparison polynomial $f_0$
gives a single Jordan block, hence a full chain of optimal histories.
When $d=2^m-1$, the degrees are exactly $1,2,4,\ldots,2^{m-1}$.
Every subset sum has a unique representation. The ideal description
for cyclic operators gives uniqueness at each level for both tasks.
\end{proof}

Taking the one-part list $(d)$ instead gives identical subset ranks
but $\Delta_k=0$ versus $\Delta_k=1$ at \emph{every} internal level.
This last comparison concerns the delay of the decision, independently
of any nesting requirement.
\begin{center}
\begingroup%
\definecolor{Ink}{HTML}{1A3345}%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{95401E}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={text=Ink,font=\small,inner sep=.4pt},
 cell/.style={minimum width=15.4mm,minimum height=7mm,rounded corners=.7mm},
 hit/.style={cell,draw=Clay,fill=Clay!8,text=Clay,line width=.68pt},
 skip/.style={cell,draw=Ink!30,fill=Ink!3,text=Ink!80}]
\node at (3,31) {$k$};
\node at (3,22.5) {$f_0$};
\node at (3,10) {$f_t$};
\draw[line width=.85pt,Sea] (16,22.5)--(135,22.5);
\foreach \i in {0,...,7}{
  \node[font=\footnotesize] at ({16+17*\i},31){$\i$};
  \node[cell,draw=Sea,fill=Sea!7,text=Sea,line width=.65pt]
  at ({16+17*\i},22.5){$X_{\i}$};
}
\draw[Clay,line width=.75pt] (16,6.5)--(16,2)--(135,2)--(135,6.5);
\foreach \i in {1,3}{\draw[Clay,line width=.75pt] ({16+17*\i},2)--++(0,4.5);}
\node[hit] at (16,10) {$\varnothing$};
\node[hit] at (33,10) {$\{1\}$};
\node[skip] at (50,10) {$\{2\}$};
\node[hit] at (67,10) {$\{1,2\}$};
\node[skip] at (84,10) {$\{4\}$};
\node[skip] at (101,10) {$\{1,4\}$};
\node[skip] at (118,10) {$\{2,4\}$};
\node[hit] at (135,10) {$\{1,2,4\}$};
\end{tikzpicture}%
\endgroup%

\end{center}
\noindent
Figure 4. For $d=7$ the upper chain contains every dimension.
Below, the unique solutions are indexed by subsets of $\{1,2,4\}$
and placed at their sums. The highlighted longest chain has three
strict inclusions. Four internal levels must pay an extra read.
\clearpage
\section{A fixed number of slots and one product per site}\label{sec:gates}
Each gate requests a left form and a fresh independent right coordinate.
Both values must be recoverable simultaneously. The product leaves the
workspace and cannot be reused. A read supplies one factor value, without mixing the two input
sides. Stored combinations may mix them.
The number and order of gates are prescribed.

\begin{theorem}\label{th:scalar}
For each block task at level $k$ there is a task with $s+1=d+2k+1$
slots and $n=13d+k-6$ gates per path, of optimal worst cost
$20d-k-6+\Delta_k$. Its subset ranks are determined by the original
subset ranks and the prescribed labels.
\end{theorem}
\begin{proof}
Use disjoint lists $Q_A,Q_B,Q_C$ of $k$ new independent left
coordinates each, and $J=(j_1,\ldots,j_r)$ of $r=d-k$ more.
Write $P(v_1,\ldots,v_m)=(v_1,\ldots,v_m,v_{m-1},\ldots,v_1)$.
Concatenate the displayed bases and lists of left factors as follows.
Reveal $F$ immediately after the last common gate.
\[
\begin{array}{rl}
\text{common}&\leg A3,\quad P(\leg A2,Q_A),\quad P(\leg A1),\quad P(J),\\
\text{continuation}&j_2,\ldots,j_r,\quad P(\leg F1),\quad
 P(\leg F2,Q_F),\quad \leg F3 .
\end{array}
\]
The list $j_2,\ldots,j_r$ is empty for $r=1$. Counting gives $n$.
The only changes to the column list are repetitions and new independent
coordinates. At each service the left projection has dimension at most
$s$, even for mixed storage, since the pure right factor is present.

Cut at service of the last common gate. The projected state $W$ contains
$j_1$. The common left demands have rank $4d$, as do the subsequent ones
with $j_1$ included. Thus at least $4d+(4d-s)$ left reads and $n$ right
reads are needed. Equality forces $\dim W=s$ and $W$ contained in
both leg spans. Indeed the $4d$ initial reads span the first leg
and $W$ lies in that span. The $s$ dimensions of $W$ and $4d-s$
further reads must span the second leg including $j_1$, of rank $4d$.
Thus $W$ lies in $V\oplus\Span J$. At the middle of $P(J)$
all common forms have appeared. Equality leaves no further common
left read, so that middle state must project onto a space containing
both $W$ and $\Span J$. Thus $W=H\oplus\Span J$ with $\dim H=3k$.

At the middle of $P(L)$ the demands on either side, including the
current gate, span $L$. For $i=1,2$ put $|L|=d+(i-1)k$.
The block's middle value counts on both sides.
The cuts of Proposition~\ref{prop:charge}, with $W$ terminal on the
prefix and initial on the suffix, give left read bounds
\[
\begin{array}{ll}
4d+3k-\dim(H\cap A_i)+|L|-s &\text{on the prefix},\\
4d-s+3k-\dim(H\cap F_i)+|L|-s &\text{on the suffix}.
\end{array}
\]
On the prefix, the two gate lists on either side have ranks summing to
$4d+|L|$. The later span already contains $\Span J$ and meets $V$ in $A_i$,
so adding $W$ costs $3k-\dim(H\cap A_i)$ dimensions. On the suffix,
include $j_1$ in the earlier list. The same count uses $F_i$, and the
initial $s$ dimensions of $W$ are free. Subtract the middle capacity
$s$ on each leg. Since $s-|L|=(3-i)k$, equality on both paths
requires $H\in\zeros_k$. Conversely,
load each full block as in Proposition~\ref{prop:charge}. The $Q$
lists fit the spare $k$ slots at block 2. Hold $J$ alongside $H$
until its last use. A right factor uses one more slot. This costs
$4d$ left reads before revelation and $3d-3k+e_F(H)+k$ after it
for any full $H$ with $e_A(H)=0$. Equation~\eqref{eq:min} and
integrality prove the claim.
\end{proof}
\noindent
With $d=2,k=1$ the first pair of Section~\ref{sec:examples} uses five
slots, $21$ right reads and $12$ or $13$ left reads in the worst case,
giving $33$ and $34$. This concerns fixed product lists. Optimizing
the multiplication tensor or reordering gates is outside this model.
\clearpage
\section{Related work and scope}
In \href{https://hexagonmath.org/2612.06358v1}{Hexagon 2612.06358v1} \cite{Reads},
two-site tests recover the full cost function for an ordered path.
Even knowing both such functions leaves the shared cost undetermined
(Section~\ref{sec:examples}). Our proofs are independent of that recovery theorem. In matroid caching \cite{BCN} a matroid
constrains the cache. Here a represented matroid records the ranks
of the demanded forms, and arbitrary linear recombination is free.
Cache-aided linear function retrieval \cite{Wan} studies delivery
to multiple users. Our cost counts individual reads along one path.

Vakil \cite[Section~3.15, Fig.~12]{Vakil} describes the generic
three-flag problem on $\Gr(3k,3d)$ with $\binom{d}{k}$ solutions
and the action on $k$-subsets. Bercovici et al.\ \cite[Section~7]{BCDLT}
give the graph configuration~\eqref{eq:graphs} and an invariant
subspace reduction in a finite factor. We use these precedents to
study read counts over the ground field, including degenerate flags,
and the cost of requiring solutions at different levels to nest.

\Credits


\begin{thebibliography}{9}
\small\setlength{\itemsep}{.28em}
\bibitem{BCDLT}
H.~Bercovici, B.~Collins, K.~Dykema, W.~S.~Li and D.~Timotin,
\href{https://doi.org/10.1016/j.jfa.2009.09.023}{Intersections of Schubert varieties and eigenvalue inequalities in an arbitrary finite factor},
\emph{J. Funct. Anal.} \textbf{258} (2010), 1579--1627.
\bibitem{Brown}
J.~L.~Brown, Jr.,
\href{https://doi.org/10.2307/2311150}{Note on complete sequences of integers},
\emph{Amer. Math. Monthly} \textbf{68} (1961), 557--560.
\bibitem{BCN}
N.~Buchbinder, S.~Chen and J.~Naor,
\href{https://doi.org/10.1007/978-3-662-44777-2_18}{Competitive algorithms for restricted caching and matroid caching},
\emph{ESA 2014}, LNCS \textbf{8737}, 209--221.
\bibitem{Vakil}
R.~Vakil, \href{https://doi.org/10.4007/annals.2006.164.489}{Schubert induction},
\emph{Ann. of Math.} (2) \textbf{164} (2006), 489--512.
\bibitem{Wan}
K.~Wan, H.~Sun, M.~Ji, D.~Tuninetti and G.~Caire,
\href{https://doi.org/10.3390/e23010025}{Cache-aided general linear function retrieval},
\emph{Entropy} \textbf{23} (2021), article 25.
\bibitem{Covers}
M.~Yuan,
\href{https://hexagonmath.org/2612.06321}{Nested minimum covers of field-reduced Grassmannians},
Hexagon 2612.06321v1 (2026).
\bibitem{Reads}
M.~Yuan,
\href{https://hexagonmath.org/2612.06358v1}{Recovering the read cost of ordered linear computations from two-site tests},
Hexagon 2612.06358v1 (2026).
\bibitem{Zas}
T.~Zaslavsky,
\href{https://doi.org/10.1016/S0095-8956(03)00035-2}{Biased graphs IV. Geometrical realizations},
\emph{J. Combin. Theory Ser. B} \textbf{89} (2003), 231--297.
\end{thebibliography}
\end{document}